\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Universal representation by linear codes}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Universal Representation of Mathematical Implications by Three-Dimensional Linear Codes},
  pdfkeywords={Linear codes, finite fields, incidence geometry, matroid representations, preservation theorems}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\cC}{\mathcal C}
\newcommand{\gr}{\operatorname{Gr}}

\newcommand{\MI}{\operatorname{MI}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\stir}[2]{\left\{\begin{smallmatrix}#1\\#2\end{smallmatrix}\right\}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Universal Representation of Mathematical Implications\\[2pt]
by Three-Dimensional Linear Codes}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Which implications can be expressed by ranks of coordinate projections
of linear codes? For constructible predicates on a finite-type scheme
over $\Z$, a single rank-three presentation works over every field.
One triple of columns tests each predicate, and each point gives one
coordinate-scaling orbit. We prove matching linear bounds on the
worst-case length for circuit inputs. The lower bound holds even for
unrestricted Boolean rank tests and uses the extension degrees over
which a counterexample exists. In dimension two we determine the minimum
length for prescribed truth patterns or positive implications.
For first-order systems over finite fields, the two rank-three
representation problems reduce to different preservation tests under
field extensions. Both tests are decidable, even with parameters.
\end{abstract}

\noindent\textbf{Keywords:} Linear codes, incidence geometry, finite fields, closure systems, matroid representations.

\noindent\textbf{2020 Mathematics Subject Classification:} 94B05, 05B35, 14G15, 03C13.

\section{What can a projection rank express?}\label{sec:intro}

Consider the rule that every solution of $x^2+x+1=0$ satisfies $1=0$.
Over $\F_2$ the rule holds vacuously. Over $\F_4$ it has two
counterexamples, and over $\F_8$ it holds again. Can a fixed list of
questions about linear dependence reproduce this behaviour?
The roots in $\F_4$ agree on every polynomial test over $\Z$,
since Frobenius interchanges them. Can we represent them separately?

Let $E$ be a finite set of labels. For an object $x$ over $K$ let
$A(x)\subseteq E$ consist of the predicates true at $x$. We call $A(x)$
its \emph{profile}. Write $\Sigma_K$ for the set of profiles that occur.
A positive implication $S\Rightarrow i$ says that every object satisfying
all predicates in $S$ also satisfies $i$. The associated closure is
\begin{equation}\label{eq:closure}
 c_K(S)=\bigcap_{\substack{A\in\Sigma_K\\ S\subseteq A}}A
 \qquad(S\subseteq E),\qquad \bigcap\varnothing=E.
\end{equation}
Thus $S\Rightarrow i$ holds precisely when $i\in c_K(S)$. For example,
with two labels $a,b$, the profiles $\{a\},\{b\}$ induce the identity
closure. Adding the empty profile changes the data but preserves every
positive implication. We will distinguish objects, profiles and
closures throughout.

A code is a subspace $C\subseteq K^N$ with its coordinates labelled.
For $I\subseteq[N]=\{1,\ldots,N\}$ set $\rho_C(I)=\dim_K\pr_I C$. This equals the rank
of the columns in $I$ of any generator matrix for $C$. A \emph{rank
presentation} specifies membership in a family of $k$-dimensional codes
and its predicates by finite Boolean combinations of tests $\rho_C(I)=j$.
The same length, membership conditions and predicates must work over
all the fields under consideration. We may prescribe only some of the ranks. Parallel columns and zero columns are permitted unless
excluded by the tests.

\paragraph{Results.}
Theorem~\ref{thm:objects} represents constructible predicates in dimension
three. Each object gives one coordinate-scaling orbit, hence exactly
$(q-1)^{N-1}$ codes over $\F_q$. For circuit inputs, the linear length
bound is optimal in order even for implications alone
(Corollary~\ref{cor:length}).

In dimension two every profile persists at all larger field sizes,
even across characteristics. Theorems~\ref{thm:capacity}
and~\ref{thm:closurecapacity} give the minimum length in terms of
first appearances. For first-order systems over finite fields,
Theorem~\ref{thm:first} tests persistence under embeddings. Profiles
must persist for exact profile sets. For implications it suffices that
failures persist. Section~\ref{sec:end} revisits the opening example
with eight columns.

\paragraph{Relation to earlier work.}
Intersection representations of implications are classical
\cite{GW,Ganter}. The geometric construction uses von Staudt arithmetic.
Kapovich and Millson \cite[Theorems~D and~E]{KM} realize polynomial
maps and affine closed subschemes over $\Z$ by based arrangements.
Especially close is the partial-rank construction of Belkale and
Brosnan \cite[Theorem~10.1 and equation~(10.1), author version]{BB}.
For affine input their framed calculation gives a factor
$|\mathrm{PGL}_3(\F_q)|(q-1)^N$ for matrices. Passing to row spaces
divides by $|\mathrm{GL}_3(\F_q)|$, giving precisely $(q-1)^{N-1}$.
Plesken and B\"achler \cite[Proposition~3.7 and Corollary~3.8]{PB}
study the orbit factor for polynomially countable matroids.
For a torus decomposition in the connected case over $\mathbb C$
see Corey and Luber \cite[Remark~4.1]{CL}.

A complete incidence pattern imposes additional constraints.
Lafforgue \cite[Th\'eor\`eme~I.14]{Laf} and Cartwright
\cite[Theorem~5.3]{Cart} realize an open subset of a product projecting
surjectively onto the input scheme, with quantitative bounds in
\cite{Cart}. Surjectivity alone need not lift each point over a small
finite field. Lee and Vakil \cite[Theorem~1.2]{LV} study singularity
types under distinctness and incidence requirements. K\"uhne,
Pendavingh and Yashfe \cite[Theorem~3.8]{KPY} relate solvability of
an atomic system over a division ring to representability of a member
of a finite family of matroids. For incidence implications and sparse
incidence systems see \cite{PS,Roy}.

We give the partial-rank construction explicitly to track labelled
predicates, auxiliary choices and circuit size. How short can the
presentation be, and what changes when only the implications must
be retained? Bell, Funk, Kim and Mayhew
\cite[Theorems~1.1 and~3]{BFKM} bound fields of representation for
matroids of general rank. Section~\ref{sec:size} fixes the base field
and treats both the least occurrence degree and common divisors of
all occurrence degrees for Boolean rank conditions in dimension three.

\section{A rank-three construction with unique normalized coordinates}
\label{sec:gates}

For column labels $P,Q,R$ write $[P,Q,R]$ for the determinant of
the indicated columns of a generator matrix. Its zero or nonzero
status is intrinsic to the code. We always use three distinct
\emph{indices}. The points represented by these indices may coincide.
On a scheme, a nonvanishing condition denotes the open on which the
minor is a unit in a local trivialization. We use $\gr(3,N)$ for the
Grassmannian of row spaces and $\Gm$ for the multiplicative group.

Arithmetic circuits use binary addition, subtraction and multiplication,
with constants $0,1$. Size counts all input coordinates (even unused
ones), constant nodes, gates and outputs. In particular, building an
integer coefficient costs the gates used to form it.

\begin{theorem}[Affine equations]\label{thm:affine}
Let $S\subseteq\A^m_{\Z}$ be defined by finitely many integer
polynomial equations. Mark any finite list of further polynomial
equalities as predicates on $S$. There is a locally closed subscheme
$\cC\subseteq\gr(3,N)_{\Z}$ specified by zero and nonzero triple minors,
with one triple minor test per predicate, and an isomorphism
\begin{equation}\label{eq:torus}
                 \cC \simeq S\times\Gm^{N-1}.
\end{equation}
The predicate loci are the inverse images of their zero schemes on $S$.
Under this isomorphism the quotient $(\Gm)^N/\Gm$ of coordinate
scalings by common scalars acts by translation on the second factor.
A joint circuit of size $s$ for the equations and marked polynomials
requires $O(1+s)$ columns and tests.
\end{theorem}

\subsection{A frame and scalar coordinates}

Use four columns $U,V,O,D$, requiring every triple among them to be
independent. Normalize the corresponding projective points to
\[
 U=(1:0:0),\quad V=(0:1:0),\quad O=(0:0:1),\quad D=(1:1:1).
\]
Once the first three points are sent to the coordinate points,
the last has all three coordinates nonzero. A diagonal change, unique
up to common scalar, sends it to $D$. Write $PQ$ for the line through
two points. Construct
\[
 I=OU\cap DV=(1:0:1),\qquad J=OV\cap DU=(0:1:1),\qquad
 W=IJ\cap UV=(1:-1:0).
\]
Each intersection uses two vanishing minors. For each new point $P$
other than $W$, impose $[U,V,P]\ne0$. For $W$ impose $[V,O,W]\ne0$.
These conditions select a coordinate chart for each column and in
particular exclude the zero column.

A scalar wire is a new point $X(a)$ on $OU$ with $[U,V,X(a)]\ne0$,
hence $X(a)=(a:0:1)$. The two tests
\begin{equation}\label{eq:read}
 [V,O,X(a)]=0\ \Longleftrightarrow\ a=0,\qquad
 [V,I,X(a)]=0\ \Longleftrightarrow\ a=1
\end{equation}
allow constant inputs and reading of outputs. Use a separate wire
even when a constant is equal to the coordinate of a frame point.

\subsection{Two arithmetic operations}

Transfer the value of $b$ to the other axis, then use it as a second
coordinate. The construction is
\begin{align*}
 Y(b)&=X(b)W\cap OV=(0:b:1),\\
 A(a,b)&=X(a)V\cap Y(b)U=(a:b:1).
\end{align*}
In $A(1,b)$ we may use $I$ for $X(1)$. For each gate create fresh
auxiliary columns, including separate columns for the two occurrences
of $A$ in a product gate. With these normalized representatives,
\begin{equation}\label{eq:operations}
\begin{aligned}
 [A(a,b),W,X(c)]&=c-a-b,\\
 [O,A(1,b),A(a,c)]&=c-ab.
\end{aligned}
\end{equation}
For an output wire $c$ of a multiplication gate, the construction
of $A(a,c)$ uses $Y(c)$. These equations are constraints on the
wires, so the use of $c$ there creates no extra choice. Subtraction
$c=a-b$ is imposed as $c+b=a$.

The following table lists the equations after dehomogenization. It
also checks uniqueness when $a=0$, $b=0$, or the characteristic is two.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
New column & Representative & Equations from the two incidences\\
\midrule
$I$ & $(x,y,1)$ & $y=0,\ x=1$\\
$J$ & $(x,y,1)$ & $x=0,\ y=1$\\
$W$ & $(1,y,z)$ & $1+y=z,\ z=0$\\
$Y(b)$ & $(x,y,1)$ & $x+y=b,\ x=0$\\
$A(a,b)$ & $(x,y,1)$ & $x=a,\ y=b$\\
\bottomrule
\end{tabular}
\end{center}
Every defining pair for a line consists of distinct projective
points, even if two independently constructed columns happen to agree.

\Needspace{8\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:affine}]
On the normalized chart introduce a scalar for every input and gate,
form the difference of the two sides of each equality, and impose the tests
in \eqref{eq:read}. The table and \eqref{eq:operations} eliminate the
auxiliary coordinates by substitutions over $\Z$. Eliminating the gate
outputs in circuit order leaves exactly the original equations, including
their scheme structure. A marked equality uses the zero test on its
difference wire. Build the absolute value of an integer by doubling
and addition, then subtract it from zero for a negative coefficient.

For an explicit count, let $v$ be the number of scalar wires, including
gate outputs, and $g$ the number of arithmetic gates after forming
differences. Besides $U,V,O,D,I,J,W$, use one column per wire.
Addition and subtraction each use two auxiliary columns, and
multiplication uses at most four. Thus $N\le 7+v+4g$. Each new column requires a bounded
number of tests, and each output uses one test.

To pass from normalized points to codes, use the Grassmannian chart
on which the columns $U,V,O$ are the identity matrix. Write
$D=(d_1,d_2,d_3)^t$ and $H=\operatorname{diag}(d_1,d_2,d_3)$.
The frame conditions say that all $d_i$ are units. For every remaining
column $P_j$, $H^{-1}P_j$ has a specified unit coordinate, the first
for $W$ and the third otherwise. Call this coordinate $t_j$. Thus
\[
                       P_j=t_j H\widehat P_j,
\]
where $\widehat P_j$ is the normalized representative in the construction.
After applying $H^{-1}$ to all columns and rescaling the frame columns,
each minor changes only by a unit. The substitutions just proved now
recover a unique point of $S$. Conversely that point and the units
$d_1,d_2,d_3,t_j$ reconstruct the chart matrix. These constructions divide only by specified units.
They are mutually inverse and natural over all commutative rings. There are $3+(N-4)=N-1$ independent units.

If the columns are multiplied by units $\lambda_j$, returning to the
identity chart multiplies $d_i$ by $\lambda_D/\lambda_{B_i}$ for
$(B_1,B_2,B_3)=(U,V,O)$, and $t_j$ by $\lambda_j/\lambda_D$.
Setting $\lambda_D=1$ shows that the ratios give arbitrary translations
of the torus. All ratios equal one exactly when all $\lambda_j$ coincide.
\end{proof}

\section{Preserving objects and their labelled profiles}\label{sec:objects}

A constructible system consists of a finite-type $\Z$-scheme $X$ and
constructible subsets $P_i\subseteq X$ for $i\in E$. A point satisfies
$P_i$ when its image lies in $P_i$. For $A\subseteq E$ write $X_A(K)$
for the points of exact profile $A$. This convention includes the
empty profile and permits $X(K)$ itself to be empty.

\begin{theorem}[Field-uniform representation]\label{thm:objects}
For every such system there is one family $\cC$ of three-dimensional
codes of length $N$, given by a conjunction of zero and nonzero triple
minors, with one zero-minor predicate for each $i\in E$, such that
for every field $K$ and every $A\subseteq E$ there is a bijection
\begin{equation}\label{eq:objects}
              \cC_A(K)\simeq X_A(K)\times(K^\times)^{N-1}
\end{equation}
natural under field embeddings. Each $x\in X(K)$ corresponds to one
orbit of codes under coordinate scaling. In particular the profiles
and positive implications agree, and
\begin{equation}\label{eq:counts}
       |\cC_A(\F_q)|=(q-1)^{N-1}|X_A(\F_q)|.
\end{equation}
For an affine constructible input given by a joint circuit of size $s$,
both $N$ and the number of tests are $O(1+s)$.
\end{theorem}

Here an affine constructible input consists of scalar variables and a
circuit computing polynomial tests, Boolean connectives, one membership
output and the label outputs. Count input wires, gates and outputs, using
bounded fan-in and charging for the construction of integer coefficients.
The size bound refers to this presentation. It does not include
obtaining a presentation of an abstract scheme.

\begin{proof}
First consider an affine input. For each test $f=0$ introduce two
scalars $b,y$ and impose
\begin{equation}\label{eq:bit}
                  bf=0,\qquad fy=1-b,\qquad by=0 .
\end{equation}
Multiplying $fy=1-b$ by $b$ gives $b^2=b$. Over a field the unique pair is $(1,0)$ if $f=0$
and $(0,f^{-1})$ otherwise. The last equation removes a free choice
of $y$ on the zero locus. For Boolean values $b,c$, the expressions
$1-b$, $bc$ and $b+c-bc$ implement negation, conjunction and
disjunction, respectively. Require the membership bit to be one.
The label bits are read by the second test of \eqref{eq:read}.
Every input point has a unique extension to all these auxiliary
coordinates. Each conversion has bounded cost.

For general $X$, choose a finite ordered affine open cover $U_1,\ldots,U_t$.
In $U_j$ take the closed complement of the union of the earlier opens,
with its reduced structure, and denote it by $Z_j$. The scheme
$Z=\coprod_j Z_j$ is affine of finite type. The map $Z(K)\to X(K)$
is bijective for every field, since a point has a unique first chart
and maps from a field factor through the reduction. The predicates pull
back to constructible subsets of $Z$ and can be written as finite
Boolean combinations of polynomial tests. Use an affine presentation of
$Z$ and apply the first part. All constructions on points commute with
field embeddings. Theorem~\ref{thm:affine} now gives \eqref{eq:objects}
and the orbit assertion.
\end{proof}

\begin{remark}[Where the scheme changes]\label{rem:scheme}
For polynomial equalities on an affine scheme, direct use of
Theorem~\ref{thm:affine} preserves the original scheme, even if it has
nilpotents. For $f$ in a ring $R$, splitting the idempotent $b$ in
\eqref{eq:bit} gives
\[
 R[b,y]/(bf,fy-1+b,by)\ \simeq\ R/(f)\times R[1/f].
\]
Indeed, $b=1$ forces $f=y=0$, and $b=0$ forces $fy=1$.
On spectra this separates the closed part from its open complement. For instance, testing
$x=0$ on the affine line separates the origin and its complement.
The fieldwise bijection in Theorem~\ref{thm:objects} does not identify
this disjoint union with the original scheme.
\end{remark}

\begin{example}[A single scalar]\label{ex:scalar}
Retain just $U,V,O,D,X$ with the frame conditions, $[O,U,X]=0$ and
$[U,V,X]\ne0$. In the identity chart the last two columns have the form
\[
               D=(d_1,d_2,d_3)^t,\qquad X=t(d_1a,0,d_3)^t .
\]
For each $a\in\F_q$ there are exactly $(q-1)^4$ codes. Thus the
factor in \eqref{eq:counts} counts distinct subspaces with labelled
coordinates. Quotienting the codes by coordinate scalings would
remove it.
\end{example}

\section{How many columns are necessary?}\label{sec:size}

A rank event is the existence of a code satisfying a fixed Boolean
combination of rank tests. Failure of a specified implication in a
rank presentation is such an event. For a fixed base field $\F_q$
write $M$ for the set of $m\ge1$ at which the event occurs over
$\F_{q^m}$. We distinguish $\min M$ from $\gcd M$. For example, the
existence of a root of either of two irreducible polynomials of
degrees two and three gives minimum two and gcd one.

\subsection{Finding a point over a controlled extension}

\begin{lemma}\label{lem:divisible}
Let $Y\subseteq\A^n_{\F_q}$ be defined by a Boolean combination of
at most $b$ zero tests on polynomials over $\F_q$ of degrees
at most $D\ge1$.
Suppose $Y$ has a geometric point. Put $H=D^n$.
For every integer $d\ge1$ such that $q^d>(2+bD)H$, there is an
integer $1\le t\le H$ with $Y(\F_{q^{dt}})\ne\varnothing$.
In particular any positive integer dividing every occurrence degree
of $Y$ is at most $H$.
\end{lemma}
\begin{proof}
Fix the pattern of vanishing and nonvanishing at the given point.
It defines an open part of the common zero locus of the vanishing
polynomials. Work over $\overline{\F}_q$ and count degrees by summing
over all irreducible components, of every dimension, without multiplicity.
The zero locus has degree sum at most $H$. Indeed, start with affine
space and track $\sum_Z\deg(Z)D^{\dim Z}$ while imposing the equations.
A component contained in the next hypersurface contributes unchanged.
On every other component the dimension drops by at least one and
the sum of the new degrees is at most $D\deg(Z)$ by the hypersurface
B\'ezout inequality \cite{Heintz}. Dropping redundancies only decreases
the sum.

Choose a component meeting the open part. Let $Z$ be the union in
$\mathbb P^n$ of the projective closures of this component and its
$q$-Frobenius conjugates. All are components of the same dimension
$k$ after closure and their total degree is at most $H$.
Remove from $Z$ the set $B$ cut out by the union of the hyperplane at
infinity and the zero sets of the homogenized nonvanishing conditions.
Every conjugate meets the required open set because the tests are
defined over $\F_q$. Thus $\dim B<k$ and its degree sum is at most
$(1+bD)H$ by B\'ezout. Both $Z$ and $B$ are Frobenius-stable.

Put $Q=q^d$. Intersect both sets successively with $k$ hyperplanes
over $\F_Q$. At each step avoid containing any geometric component
of either current section. Such a hyperplane exists. The coefficient
vectors in $\F_Q^{n+1}$ whose form vanishes identically on one
component lie in a proper $\F_Q$-linear subspace, even if the
component itself is not defined over $\F_Q$. A coordinate form
nonzero somewhere on it proves properness. There are at most
$(2+bD)H<Q$ components, since proper hyperplane sections do not
increase degree sums. Each component excludes at most $Q^n$ vectors,
so together they exclude fewer than $Q^{n+1}$.

Each positive-dimensional projective component meets the chosen
hyperplane in dimension one less. Isolated points are avoided.
At the end the section of $B$ is empty and the section of $Z$ is a
nonempty set of at most $H$ points satisfying the chosen pattern.
For $k=0$ this holds without any cuts. An orbit of $Q$-Frobenius on this set has length $t\le H$,
giving the asserted point. For a common divisor $w$ choose $d$
sufficiently large and coprime to $w$. Then $w\mid dt$ implies $w\mid t$.
\end{proof}

\subsection{From ranks to quadratics}

\begin{theorem}[Occurrence degrees]\label{thm:length}
For a rank event on three-dimensional codes of length $N\ge4$ with
$M\ne\varnothing$, put
\[
 H_N=4^{N-4},\qquad
 d_N=\min\{d\ge1:q^d>2(1+\tbinom N3)H_N\}.
\]
Then, independently of the number and arity of the rank tests,
\begin{equation}\label{eq:length}
             \gcd M\le H_N,\qquad \min M\le d_N H_N .
\end{equation}
\end{theorem}

\begin{proof}
Choose a witness. Suppose first it has no four columns forming a
projective frame. Choose a basis $U,V,O$. Every nonzero column lies
on a side of the coordinate triangle. If two sides have nonvertex
points, say $P\in UV$ and $Q\in UO$, then $V,O,P,Q$ form a frame.
Thus the nonzero points lie on a line with just one distinct point
off it. This pattern, including repetitions and zero columns, can be
realized whenever $q^m+1\ge N-1$, by assigning distinct points on
the projective line. It follows that $M$ contains all $m\ge d_N$.

Otherwise normalize a frame as in Section~\ref{sec:gates}. Fix the
zero columns. According to its coordinates in the witness, scale each
other nonframe column to one of the forms
\[
                  (x,y,1)^t,\qquad (1,y,0)^t,\qquad (0,1,0)^t .
\]
Use separate variables in each column. The third row is constant, so expansion along this row
makes every triple minor a polynomial of degree at most two. There are
at most $2(N-4)$ variables. The independent triples determine every
rank because any independent set extends to a basis. The given event
on this chart is therefore a Boolean combination of at most $\binom N3$
distinct quadratic or lower-degree tests.

The chart contains the normalized witness, and each solution on it
still witnesses the event. Its set of occurrence degrees is a nonempty
subset of $M$. Apply Lemma~\ref{lem:divisible} with $D=2$, using
$d=d_N$ for the minimum and $w=\gcd M$ for the divisibility assertion.
\end{proof}

\begin{corollary}[Worst-case length]\label{cor:length}
For each $r\ge1$ there is a system of circuit size $O(r)$ for which
every three-dimensional presentation preserving the positive
implications over finite fields has length at least
$4+\lceil r/2\rceil$. Thus the linear bound of
Theorem~\ref{thm:objects} is optimal in order.
\end{corollary}
\begin{proof}
Use the equations of Conway's tower \cite[p.~138]{Pop}, written over
$\Z$ and evaluated in characteristic two.
\begin{equation}\label{eq:tower}
 t_0=1,\qquad x_i^2+x_i=t_{i-1},\qquad
 t_i=t_{i-1}x_i\qquad(1\le i\le r).
\end{equation}
The absolute trace of $t_0$ in $\F_2$ is one.
Suppose $t_{i-1}$ has absolute trace one in the field generated by
the earlier roots. There $X^2+X=t_{i-1}$ has no solution, since
$\operatorname{Tr}(x^2+x)=0$. Each root generates a quadratic extension
and the two roots differ by one. The relative trace of $t_i$ is
$t_{i-1}$, so transitivity gives absolute trace one again. Induction
shows that every solution generates $\F_{2^{2^r}}$ over $\F_2$ and
that solutions exist there. Thus a solution over $\F_{2^m}$ exists
exactly for $2^r\mid m$.

Give the solution set one always-false predicate. Failure of the rule
from the empty premise has the same set $M$ in any presentation of
these implications. Length three is impossible since the unique
three-dimensional code then has field-independent ranks.
Applying \eqref{eq:length} with $\gcd M=2^r$ gives the claim.
\end{proof}

\begin{remark}[How late can a first witness appear?]\label{rem:first}
For $q=2$ the largest possible $\min M$ among nonempty events of length
$N$ is $2^{\Theta(N)}$. Indeed $d_N=O(N)$ in \eqref{eq:length}.
Conversely, \eqref{eq:tower} uses at most $8+13r$ columns. Begin with
$U,V,O,D,I,J,W,X(t_0)$. At each step add three wires for $x_i,x_i^2,t_i$,
at most eight auxiliary columns for two products and two for the sum,
testing the sum against the existing wire for $t_{i-1}$. Use
$r=\lfloor(N-8)/13\rfloor$ for $N\ge21$ and pad with zero columns.
This gives $\min M=2^r$. One can even fix the full rank function of a
witness over $\F_{2^{2^r}}$. Every realization of it satisfies the
tests, and scalar extension supplies all multiples of $2^r$.
\end{remark}

\section{The exact boundary in dimension two}\label{sec:two}

Here we count columns, allow arbitrary Boolean rank tests for membership
and labels, and use no external parameters.

\subsection{Patterns and available lengths}

List the prime powers $q_1=2,q_2=3,q_3=4,\ldots$ in increasing order,
with $q_0=0$. Using Stirling numbers of the second kind, put for $N\ge2$
\begin{equation}\label{eq:capacity}
 B_i(N)=\sum_{h=q_{i-1}+2}^{\min(N,q_i+1)}
                    \stir{N+1}{h+1}.
\end{equation}
Empty sums vanish. For $N\ge3$, $B_1$ includes both $h=2$ and $h=3$.

\begin{lemma}\label{lem:patterns}
The number of distinct rank-two column-rank functions on $[N]$
realizable for the first time at field size $q_i$ is $B_i(N)$.
Each function persists at all larger field sizes and over every
infinite field.
\end{lemma}
\begin{proof}
The rank function records a set of zero columns and a partition of the
remaining indices into $h\ge2$ parallel classes. Conversely these data
determine all ranks. Adjoining a marker to the block of zero columns
gives a partition of $N+1$ elements into $h+1$ blocks, the standard
enumeration of rank-two matroids \cite[\S2.4]{PP}.
Such a pattern can be realized precisely when the projective line has
at least $h$ points. It has $q+1$ over $\F_q$. This gives
\eqref{eq:capacity}, including gaps between successive prime powers.
\end{proof}

\begin{theorem}[Minimum length for profiles]\label{thm:capacity}
Fix $N\ge2$ and prescribe $\Sigma_i\subseteq 2^E$ at each $q_i$.
Set $\Sigma_0=\varnothing$. A rank-two presentation of length $N$
exists exactly when, for every $i\ge1$,
\begin{equation}\label{eq:profilecapacity}
 \Sigma_{i-1}\subseteq\Sigma_i,\qquad
 |\Sigma_i\setminus\Sigma_{i-1}|\le B_i(N).
\end{equation}
Over infinite fields require the eventual value as well. The minimum length is the least feasible $N$.
\end{theorem}
\begin{proof}
A rank function carries either no accepted code or a single fixed
profile. A new profile needs a distinct newly available rank function,
proving necessity. Conversely assign each new profile to one unused
rank function first available at that stage. Accept just the assigned
functions and set the labels as prescribed. Each function is isolated
by a conjunction fixing the independent pairs, since these pairs
are the bases. Any union is a finite disjunction. This works on
infinite fields as well, since all patterns eventually appear.
\end{proof}

If zero columns are forbidden, replace $\stir{N+1}{h+1}$ by
$\stir{N}{h}$ in \eqref{eq:capacity}. This substitution applies to the
length criteria for both profiles and implications.

\subsection{Which profiles must appear?}

Write $\Fix(c)$ for the closed sets of a closure $c$ on $E$ and
$\MI(c)$ for the proper meet-irreducible closed sets. A member of
$\MI(c)$ is different from $E$ and cannot be expressed as the
intersection of two strictly larger closed sets. The classical
generation criterion \cite[\S5]{Ganter} is
\begin{equation}\label{eq:generators}
 \Sigma\text{ induces }c \quad\Longleftrightarrow\quad
                     \MI(c)\subseteq\Sigma\subseteq\Fix(c).
\end{equation}
Indeed the closed sets are intersections of profiles. A proper
meet-irreducible must be a factor in any such expression of itself.
Conversely, repeatedly factoring reducible closed sets terminates
by finiteness, and $E$ is the empty intersection.

\begin{theorem}[Minimum length for implications]\label{thm:closurecapacity}
Prescribe closures $c_i$ at $q_i$, and put $L_i=\Fix(c_i)$ and
$L_0=\{E\}$. A rank-two presentation of length $N\ge2$ realizes these
closures if and only if
\begin{equation}\label{eq:closurecapacity}
 L_{i-1}\subseteq L_i,\qquad
          |\MI(c_i)\setminus L_{i-1}|\le B_i(N)
                    \qquad(i\ge1).
\end{equation}
The minimum length is the least such $N$. For all fields, the closures
on infinite fields must also equal the eventual value.
\end{theorem}
\begin{proof}
As profiles accumulate, all previously closed sets remain closed.
By \eqref{eq:generators} any member of $\MI(c_i)\setminus L_{i-1}$
must first occur at $i$. This proves necessity.

Conversely, take $\Sigma_i^*=\bigcup_{1\le j\le i}\MI(c_j)$.
These sets are nested and induce $c_i$ by \eqref{eq:generators}.
If a member of $\MI(c_i)$ was already closed at the preceding stage,
it was meet-irreducible there, since any decomposition would persist
in $L_i$. Thus the new profiles at $i$ are exactly the ones counted
in \eqref{eq:closurecapacity}. Apply Theorem~\ref{thm:capacity}.
\end{proof}

For a fixed finite set of labels, a nested chain eventually stabilizes.
Every term $B_i(N)$ for fixed $i$ tends to infinity with $N$, since it
eventually includes a Stirling number with fixed second argument at
least three. Thus nesting alone suffices when the length is unrestricted
and only finite fields are considered.

\begin{example}[Two new profiles at size three]\label{ex:length}
Take $E=\{a,b\}$. Prescribe the constant closure with value $E$ over
$\F_2$ and the identity closure from $\F_3$ onwards. Both singleton
profiles are first required at size three. Length four supplies just
one new pattern, while length five supplies
$\stir{6}{5}=15$. The minimum is five. Concretely, require the first
four columns to be pairwise independent and the fifth to be nonzero
and parallel to the first or second. Use these last two parallelism
tests for $a,b$. This realizes the minimum even with single rank tests
for the labels.
\end{example}

\begin{proposition}[Counting in dimension two]\label{prop:counttwo}
Let $N\ge2$. The possible numbers $n_A(q)$ of labelled codes with
exact profile $A$ over $\F_q$, simultaneously for all $A$ and $q$, are
\begin{equation}\label{eq:two-count}
 n_A(q)=\sum_{2\le h\le m\le N}
        a_{A,m,h}(q-1)^{m-2}(q-1)_{\underline{h-2}},
 \qquad
 \sum_{A\subseteq E}a_{A,m,h}\le \binom Nm\stir{m}{h},
\end{equation}
where the coefficients are nonnegative integers independent of $q$ and
$(x)_{\underline j}=x(x-1)\cdots(x-j+1)$, with empty product one.
\end{proposition}
\begin{proof}
For a fixed rank pattern with $m$ nonzero columns and $h$ classes, assign
distinct projective points to the classes and then choose each column
scale. The number of matrices is
$(q+1)_{\underline h}(q-1)^m$. Each code has exactly
$|\mathrm{GL}_2(\F_q)|=(q+1)q(q-1)^2$ such matrices. Division gives
the summand factor in \eqref{eq:two-count}, which vanishes automatically
if $h>q+1$. There are $\binom Nm\stir{m}{h}$ patterns of this type.
They can be assigned independently to profiles or rejected, proving
both directions.
\end{proof}

\begin{corollary}[Critical dimension]\label{cor:critical}
Three is the least dimension that represents all finite lists of constructible
predicates on finite-type $\Z$-schemes, even if only positive implications
on finite fields must
be preserved and arbitrary Boolean rank tests are allowed.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:objects} gives sufficiency. Dimension zero gives only the zero code.
In dimension one the rank
function is determined by the nonempty support of a row, so all patterns
are field-independent. In dimension two all patterns are available
once $q\ge N-1$. Return to $x^2+x+1=0$ with a single always-false
predicate. This polynomial is irreducible over $\F_2$ and has a root
in $\F_{2^m}$ precisely for even $m$. Thus the implication from the
empty premise alternates indefinitely, ruling out every smaller dimension.
\end{proof}

\section{Which first-order systems have rank presentations?}\label{sec:logic}

We now work over all finite fields. A first-order system consists of
ring formulas $\alpha(x,u)$ for membership and $\beta_i(x,u)$ for the
labels, with integer coefficients. The tuple $u$ gives optional parameters.
We compare $\Sigma_K(a)$ and $c_K(a)$ in the fibre $u=a$ and keep
$a$ under every embedding $K\hookrightarrow L$. An embedding will be
written as an inclusion after identifying its source with its image.

For $u$ empty we keep the definition in Section~\ref{sec:intro},
with no frame requirement. For nonempty $u$ a \emph{parametrized
rank-three presentation} includes the frame of Section~\ref{sec:gates}
and a specified scalar column on $OU$ off $UV$ for each parameter.
Reading these columns after normalization defines a map
$\pi_K:\cC(K)\to K^{|u|}$. The total space and its labels still use
fixed rank tests. The value $a$ is supplied externally, and we
evaluate the predicates on $\pi_K^{-1}(a)$. This distinction matters
because rank tests alone need not distinguish individual scalars.

\subsection{Extension preservation with parameters}

The following lemma permits us to handle formulas with free variables
and all small fields at once. We include the model-theoretic argument
to specify exactly which preservation principle is needed.

\begin{lemma}[Finite fields and embeddings]\label{lem:preservation}
A ring formula $\varphi(u)$ is equivalent on all finite fields to
an existential formula with quantifier-free matrix if and only if
\begin{equation}\label{eq:extension}
 K\models\varphi(a)\ \Longrightarrow\ L\models\varphi(a)
 \qquad(K\subseteq L\text{ finite fields},\ a\in K^{|u|}).
\end{equation}
\end{lemma}

\begin{proof}
An existential witness persists under embeddings. For the converse,
let $T$ be the common first-order theory of finite fields. Its infinite
models are the pseudo-finite fields \cite{Ax,Ch}. By Kiefe's reduction
\cite{Kiefe}, in the form of \cite[Corollary~4.7]{Ch}, there is a Boolean
combination $\psi(u)$ of formulas
\begin{equation}\label{eq:root}
                       \exists z\ f_j(u,z)=0,\qquad f_j\in\Z[u,z],
\end{equation}
equivalent to $\varphi$ on all infinite models of $T$. Compactness
gives $Q\ge2$ such that this equivalence holds uniformly for all tuples
in all finite fields of size at least $Q$. Indeed, arbitrarily large
counterexamples would give an infinite model of $T$ with a counterexample.
Let $D$ bound the degrees in $z$, taking $D\ge1$.

\emph{Finite extensions of models.}
For each fixed $d\ge1$, extension by a root of a monic irreducible
polynomial of degree $d$ is uniformly interpreted using $d$-tuples
with operations modulo that polynomial. Irreducibility in fixed degree
is first-order. For each $\sigma\in T$, the assertion that every such
quotient satisfies $\sigma$ holds in all finite fields, hence belongs to
$T$. The same applies to preservation of $\varphi$ from the base
into each quotient, by \eqref{eq:extension}. Every model of $T$ is
perfect, since surjectivity of the $p$th power map in characteristic
$p$ holds for each prime $p$. The primitive element theorem therefore
shows that every finite extension of a model is again a model and
preserves $\varphi$ upwards.

\emph{Arbitrary inclusions of models.}
Take $K\subseteq L$ with both models of $T$ and $K\models\varphi(a)$.
We may suppose $L$ infinite. For each test \eqref{eq:root} true in
$L$ choose one root, using zero for an identically zero specialization.
The roots generate a finite extension $K'/K$ inside $L$.
All tests at $a$ agree between $K'$ and $L$, and
$K'\models\varphi(a)$. For $K'$ infinite or of size at least $Q$,
the equivalence with $\psi$ proves $L\models\varphi(a)$.

If $K'$ is smaller, take a finite extension $F/K'$ of prime degree
$r>D$ large enough that $|F|\ge Q$. Such an extension need not lie
in $L$. No root test changes, since a new root of a nonzero polynomial
of degree at most $D$ would have degree $r$ over $K'$. Thus
\[
 F\models\varphi(a)\ \Longrightarrow\
 F\models\psi(a)\ \Longrightarrow\
 L\models\psi(a)\ \Longrightarrow\ L\models\varphi(a).
\]
The first premise holds by finite extension preservation.

\emph{Existential form.}
For completeness, apply the diagram argument for the relative
\L o\'s--Tarski theorem. Name $a$ by constants. For each
$(K,a)\models T+\varphi(a)$, the atomic and negated atomic diagram
of $K$ together with $T$ implies $\varphi(a)$, since every model of
that diagram contains an embedded copy of $K$. Compactness supplies a
finite conjunction from the diagram. Replacing the other named
elements by existential variables gives a formula true at $(K,a)$
and implying $\varphi$ modulo $T$. These formulas cover all models of
$T+\varphi(a)$, so by compactness a finite disjunction suffices.
This is equivalent to an existential formula, also allowing the
identically false case.
\end{proof}

\begin{proposition}[Effective test]\label{prop:effective}
The property in \eqref{eq:extension} is decidable. For $Q,\psi,D$
as in the proof, it suffices and is necessary to check the following.
\begin{enumerate}
\item For each prime $r\le D$, check preservation in every degree-$r$
extension of finite fields.
\item Check all prime-degree extensions whose target has size less than $Q$.
\item Over every field of size less than $Q$, check
$\varphi(a)\Rightarrow\psi(a)$ for all tuples.
\end{enumerate}
When the tests pass, an equivalent existential formula can be found.
\end{proposition}
\begin{proof}
For necessity of the third test, pass from the small field to one
of sufficiently large prime degree $r>D$. The root tests stay fixed
and $\varphi$ holds in the larger field whenever it holds below.
For sufficiency consider a prime degree not covered by the first two
tests. The degree exceeds $D$ and the target size is at least $Q$.
In the source, $\varphi$ implies $\psi$ by the third test or by the
large-field equivalence. The root tests persist unchanged, so
$\varphi$ holds in the target. Factor any extension of finite fields
into steps of prime degree.

Ax's decidability theorem \cite[Theorem~13]{Ax} allows a search over
pairs $(Q,\psi)$ by testing the universal closure of the equivalence
subject to the size bound. The proof of Lemma~\ref{lem:preservation}
guarantees termination. The first test is a finite list of sentences
using the fixed-degree interpretation, again decided by Ax. The other
two tests are finite enumerations. If successful, enumerate existential
formulas and use Ax to test equivalence on finite fields. The lemma
ensures termination of this last search. No complexity bound for the
search is asserted.

Decidability alone also follows by running two searches in parallel.
One enumerates finite extensions and tuples violating
\eqref{eq:extension}. The other searches for an equivalent existential
formula as above. The three tests identify which prime degrees and
small-field exceptions actually require inspection.
\end{proof}

\noindent\textit{Why keep both small-field checks?} For $\varphi=\forall z\,(z^2=z)$
take $\psi$ false, $Q=3$ and $D=1$. Only the third test detects
the exception at $\F_2$. Conversely, if $\varphi$ says that the field
does not have four elements, take $\psi$ true, $Q=5$ and $D=1$.
Only the second test detects failure from $\F_2$ to $\F_4$.

\subsection{Applying the test to profiles and implications}

\begin{theorem}[First-order realization criterion]\label{thm:first}
For a first-order system with optional parameters over finite fields,
the following assertions hold.
\begin{enumerate}
\item A rank-three presentation with exactly the given profiles in
every fibre exists if and only if
$\Sigma_K(a)\subseteq\Sigma_L(a)$ for every finite-field inclusion
$K\subseteq L$ and every parameter tuple $a$ from $K$.
\item A rank-three presentation with exactly the given positive
implications in every fibre exists if and only if
$c_L(a)\le c_K(a)$ for all such inclusions and tuples, with the order
on closures taken pointwise.
\end{enumerate}
Both questions are decidable. In either case, when the condition holds,
one can construct the presentation with a conjunction of triple-minor
conditions and one vanishing triple minor per label.
\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}
Scalar extension preserves every column rank and each normalized
parameter. It therefore preserves the profile of each code and any
witness to the failure of an implication, proving necessity.

For the first assertion use the occurrence formulas
\[
 \theta_A(u)=\exists x\left(\alpha(x,u)\land
       \bigwedge_{i\in A}\beta_i(x,u)\land
       \bigwedge_{i\notin A}\neg\beta_i(x,u)\right).
\]
For the second use the closedness formulas
\[
 \eta_A(u)=\bigwedge_{i\notin A}\exists x
   \left(\alpha(x,u)\land\bigwedge_{j\in A}\beta_j(x,u)
                  \land\neg\beta_i(x,u)\right).
\]
The witnesses for different $i$ may differ. The second formula says
$c_K(a)(A)=A$, including $A=E$ by the empty conjunction convention.
Since a closure is recovered by intersecting its closed supersets,
\[
 c_L(a)\le c_K(a)
 \quad\Longleftrightarrow\quad
 \Fix(c_K(a))\subseteq\Fix(c_L(a)).
\] Thus the two conditions of the theorem
are precisely preservation of every $\theta_A$ or every $\eta_A$,
respectively.

By Lemma~\ref{lem:preservation} replace each formula in the chosen list
by $\exists y_A\,\gamma_A(u,y_A)$ with quantifier-free matrix.
Use a separate piece for each $A$, with coordinates $(u,y_A)$ satisfying
$\gamma_A$ and constant profile $A$. The finite disjoint union is
constructible in an affine space, using distinct coordinate unit vectors
as tags and padding unused witness coordinates with zeros.
Theorem~\ref{thm:objects} applies with the $u$ coordinates retained as
scalar wires. In the first case it realizes exactly the requested
profiles. In the second case it realizes all the closed sets, which
induce the requested closure by \eqref{eq:generators}.
Proposition~\ref{prop:effective} supplies the decision and construction.
\end{proof}

In both assertions one can equivalently ask for an affine constructible
family over $\Z$ with parameter projection. The disjoint union above
supplies one, and each point retains its profile under scalar extension.
Formula~\eqref{eq:counts} now counts the new witnesses, which can have
different multiplicities from the original objects.

\begin{example}[Two different tests]\label{ex:fo}
Let the singleton profiles $\{a\},\{b\}$ always occur, with the empty
profile added exactly when $\forall z\,(z^2=z)$, i.e., over $\F_2$.
The closure is always the identity. The empty profile disappears over
$\F_4$, precluding a rank presentation of the exact profiles.
\end{example}

\begin{example}[A fixed parameter]\label{ex:fixed}
Give the fibre $x^2=u$ one always-false label. The rule from the empty
premise fails precisely at squares, and roots persist under embeddings.
If instead the fibre is a singleton at nonsquares and empty elsewhere,
the rule for $u=2$ fails over $\F_3$ and holds over $\F_9$.
Even the closure then has no rank presentation.
\end{example}

\subsection{Computing the minimum in dimension two}

\begin{corollary}\label{cor:decidetwo}
For a parameter-free first-order system over finite fields, one can
decide whether its profile sets, or just its positive implications,
have a rank-two presentation. In the affirmative case one can compute
the minimum length and a presentation attaining it.
\end{corollary}
\begin{proof}
Use the finite list of sentences $\theta_A$ for profiles or $\eta_A$
for implications. For each sentence, Ax's theorem \cite{Ax} decides
whether it is false in every finite field. If it is ever true, enumerate
the prime powers in increasing order to find the first size $q_A$
at which it holds. Use Ax's theorem again to decide whether it holds
in every finite field of size at least $q_A$. This size condition is
first-order, since it asks for $q_A$ distinct elements.

A failed test violates nesting. Otherwise the finitely many first
sizes determine all changes in the profile sets or closed sets.
Use Theorem~\ref{thm:capacity} or~\ref{thm:closurecapacity} at those
sizes and search $N=2,3,\ldots$ in order. The capacities at each fixed
size tend to infinity, so the search terminates. The assignments in
the proofs give the required rank tests.
\end{proof}

\section{An eight-column example}\label{sec:end}

Return to $x^2+x+1=0$. The same pattern of truth over
$\F_2,\F_4,\F_8$ occurs in the incidence theorem of Pylyavskyy and
Skopenkov \cite[Proposition~4.9, preprint]{PS} for $k=3$.
Their condition concerns nontrivial cube roots of unity.
In characteristic three the equation here also counts $x=1$.

We use the classical M\"obius--Kantor configuration in the coordinates
of Corey and Luber \cite[Proposition~4.2, equation~(11)]{CL}.
We verify the necessary partial ranks directly over any field.
Write $ijk$ for the minor on columns $i,j,k$. Require a frame in
columns $1,2,3,4$ and impose the following conditions.
\[
\begin{array}{ll}
 \text{Nonzero} & 125,\ 236,\ 237,\ 238,\\
 \text{Zero} &235,\ 145,\ 126,\ 347,\ 248,\ 368,\ 567,\ 178 .
\end{array}
\]
Normalize the frame to $U,V,O,D$. The four nonzero tests select a
nonzero third entry in column 5 and nonzero first entries in columns
6 through 8. Scale these entries to one. The first five zero tests give
\[
 \begin{pmatrix}
 1&0&0&1&0&1&1&1\\
 0&1&0&1&1&a&1&c\\
 0&0&1&1&1&0&b&1
 \end{pmatrix}.
\]
The last three minors are $c-a$, $1-a-b$ and $1-bc$.
They vanish precisely when $c=a$, $b=1-a$ and $a^2-a+1=0$.
Thus $x=-a$ gives a bijection between normalized matrices and roots,
including the double root in characteristic three counted as a single
field point.

Use the vanishing of $123$ as the always-false label.
As in the proof of Theorem~\ref{thm:affine}, each root gives exactly
$(q-1)^7$ labelled codes. The table lists the codes that violate the rule
from the empty premise.
\begin{center}
\begin{tabular}{@{}lrrc@{}}
\toprule
Field & Distinct roots & Codes witnessing failure & Rule holds\\
\midrule
$\F_2$ & 0 & 0 & yes\\
$\F_3$ & 1 & 128 & no\\
$\F_4$ & 2 & $4{,}374$ & no\\
$\F_8$ & 0 & 0 & yes\\
$\F_{16}$ & 2 & $341{,}718{,}750$ & no\\
\bottomrule
\end{tabular}
\end{center}
Failure persists from $\F_4$ to $\F_{16}$. It disappears at size eight,
which is possible because $\F_8$ contains no copy of $\F_4$.
The two roots over $\F_4$ have the same profile and distinct scaling
orbits. Either orbit suffices to falsify the rule.

\Needspace{15\baselineskip}

\pdfbookmark[1]{Funding}{funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\pdfbookmark[1]{AI use declaration}{aiuse}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\clearpage
\pdfbookmark[1]{References}{bib}


\begin{thebibliography}{99}
\small
\bibitem{Ax}
J. Ax, The elementary theory of finite fields,
\emph{Ann. of Math.} (2) \textbf{88} (1968), 239--271.
\href{https://people.maths.ox.ac.uk/bays/mtpsf/Ax68.pdf}{Full text}.

\bibitem{BB}
P. Belkale and P. Brosnan, Matroids, motives, and a conjecture of
Kontsevich, \emph{Duke Math. J.} \textbf{116} (2003), 147--188.
\href{https://doi.org/10.1215/S0012-7094-03-11615-4}{DOI}.
\href{https://www.math.umd.edu/~pbrosnan/Papers/motivesduke.pdf\#page=20}{Author version}.

\bibitem{BFKM}
J. Bell, D. Funk, B. D. Kim and D. Mayhew, Effective versions of
two theorems of Rado, \emph{Q. J. Math.} \textbf{71} (2020), 599--618.
\href{https://doi.org/10.1093/qmathj/haaa001}{DOI}.
\href{https://dillon128.github.io/BFKM.pdf}{Author version}.

\bibitem{Cart}
D. Cartwright, Lifting matroid divisors on tropical curves,
\emph{Res. Math. Sci.} \textbf{2} (2015), Article 23.
\href{https://doi.org/10.1186/s40687-015-0041-x}{DOI}.

\bibitem{Ch}
Z. Chatzidakis, \emph{Notes on the model theory of finite and
pseudo-finite fields}, Helsinki lecture notes, 2009.
\href{https://www.math.ens.psl.eu/~zchatzid/papiers/Helsinki.pdf}{Full text}.

\bibitem{CL}
D. Corey and D. Luber, The Grassmannian of $3$-planes in $\mathbb C^8$
is sch\"on, \emph{Algebr. Comb.} \textbf{6} (2023), 1273--1299.
\href{https://doi.org/10.5802/alco.302}{DOI}.

\bibitem{Ganter}
B. Ganter, Random extents and random closure systems, in
\emph{Concept Lattices and Their Applications 2011}, CEUR Workshop
Proceedings \textbf{959}, 309--318.
\href{https://ceur-ws.org/Vol-959/paper21.pdf}{Full text}.

\bibitem{GW}
B. Ganter and R. Wille, \emph{Formal Concept Analysis: Mathematical
Foundations}, Springer, Berlin, 1999.
\href{https://doi.org/10.1007/978-3-642-59830-2}{DOI}.

\bibitem{Heintz}
J. Heintz, Definability and fast quantifier elimination in algebraically
closed fields, \emph{Theoret. Comput. Sci.} \textbf{24} (1983), 239--277.
\href{https://doi.org/10.1016/0304-3975(83)90002-6}{DOI}.

\bibitem{KM}
M. Kapovich and J. J. Millson, Moduli spaces of linkages and arrangements,
in \emph{Advances in Geometry}, Progr. Math. \textbf{172},
Birkh\"auser, 1999, 237--270.
\href{https://doi.org/10.1007/978-1-4612-1770-1_11}{DOI}.
\href{https://www.math.ucdavis.edu/~kapovich/EPR/mod.pdf}{Author version}.

\bibitem{Kiefe}
C. Kiefe, Sets definable over finite fields: their zeta-functions,
\emph{Trans. Amer. Math. Soc.} \textbf{223} (1976), 45--59.

\bibitem{KPY}
L. K\"uhne, R. Pendavingh and G. Yashfe, Von Staudt constructions for
skew-linear and multilinear matroids, \emph{Comb. Theory}
\textbf{3} (2023), no.~1, Paper~16.
\href{https://doi.org/10.5070/C63160429}{DOI}.

\bibitem{Laf}
L. Lafforgue, \emph{Chirurgie des grassmanniennes}, CRM Monogr. Ser.
\textbf{19}, Amer. Math. Soc., Providence, RI, 2003.
\href{https://doi.org/10.1090/crmm/019}{DOI}.
\href{https://laurentlafforgue.org/math/M02-31.pdf\#page=48}{Author version}.

\bibitem{LV}
S. H. Lee and R. Vakil, Mn\"ev--Sturmfels universality for schemes,
in \emph{A Celebration of Algebraic Geometry}, Clay Math. Proc.
\textbf{18} (2013), 457--468.
\href{https://www.claymath.org/library/proceedings/cmip018c.pdf\#page=468}{Proceedings}.

\bibitem{PP}
R. Pendavingh and J. van der Pol, Enumerating matroids of fixed rank,
\emph{Electron. J. Combin.} \textbf{24} (2017), no.~1, Paper~1.8.
\href{https://www.combinatorics.org/ojs/index.php/eljc/article/view/v24i1p8}{Article}.

\bibitem{PB}
W. Plesken and T. B\"achler, Counting polynomials for linear codes,
hyperplane arrangements, and matroids, \emph{Doc. Math.}
\textbf{19} (2014), 285--312.
\href{https://doi.org/10.4171/DM/447}{DOI}.

\bibitem{Pop}
R. Popovych, Multiplicative orders of elements in Conway's towers of
finite fields, \emph{Algebra Discrete Math.} \textbf{25} (2018), 137--146.
\href{https://www.mathnet.ru/eng/adm649}{Article}.

\bibitem{PS}
P. Pylyavskyy and M. Skopenkov, Incidences, tilings, and fields,
\emph{Int. Math. Res. Not.} (2026), no.~7, rnag046.
\href{https://doi.org/10.1093/imrn/rnag046}{DOI}.
\href{https://arxiv.org/abs/2505.02229}{arXiv:2505.02229}.

\bibitem{Roy}
B. Roy, Sparse point-line incidence systems: realizability, universality,
and nilpotence, preprint (2026).
\href{https://arxiv.org/abs/2612.08355}{arXiv:2612.08355}.
\end{thebibliography}
\end{document}